\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\JJ}{\mathcal J}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zen}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\allowdisplaybreaks
\title[Optimal robust two-sample testing]{Optimal adaptive sampling and error exponents for two-sample rank tests under adversarial replacements}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal adaptive sampling and error exponents for two-sample rank tests under adversarial replacements}}
\begin{document}
\begin{abstract}
Which sample should a two-sample test enlarge next if either sample can be rewritten after every observation? We give a rank rule that attains the minimum worst-case time to rejection to first order in every positive moment. With false alarm probability $\alpha$, the time is $\log(1/\alpha)/C$, where $C$ is the capacity of a binary channel formed by clipping the two clean laws. We characterize all positive normalizations under which both capacity-achieving input probabilities are nonincreasing in the less noisy order. This comparison controls the cost of arbitrary changes to the estimated allocation. The rule also selects among heterogeneous sources. At prescribed sizes we obtain the optimal tradeoff between false alarm and miss exponents, with a separate finite-sample formula for singular laws given a separating set. The converses allow randomized procedures observing full reported values. One rank partition computable in $O(N\log N)$ operations on $N$ observations attains the rates, including arbitrarily unbalanced sizes under equivalent laws. The null guarantee controls the expected supremum of evidence over sizes, reports and covering budgets under exchangeability.
\end{abstract}
\maketitle

\section{What a calibration sample can certify}

A monitoring system keeps a reference sample of scores and compares it to a stream of new scores. An audit may revise some scores on either side. How much evidence against exchangeability survives every allowed revision? How rapidly can the probability of missing a change decrease if revisions can also hide that change? A single statistic answers both questions. For instance, if a fraction $\epsilon$ of the reference scores may be replaced under either hypothesis and the stream is intact, exponential detection at fixed level is possible precisely when
\[
                         \TV(P,Q)>2\epsilon
\]
for $2\epsilon<1$ and comparable growing sample sizes. Here $P,Q$ are the two clean score distributions and $\TV(P,Q)=\sup_C|P(C)-Q(C)|$. If only false alarms require protection against replacement, the threshold is $\epsilon$.

When a fresh observation can be obtained from either sample, the sampling decision itself is part of the test. If the two laws were known and the data clean, the best proportion would maximize the information between the sample label and the observation. Under replacements, even a long sequence of reports can suggest different optimal proportions on successive looks. Theorem~\ref{thm:active} shows that the test can nevertheless match an oracle that knows both laws and all four replacement fractions. It takes the next observation from the side with the larger divergence from the current pooled law, after clipping. Theorem~\ref{thm:sources} also lets the test choose which comparison to pursue.

The proof uses a property of binary channels of independent interest. Under the less noisy order, a capacity-achieving input probability can increase, but its ratio to capacity can only decrease. Theorem~\ref{thm:channel} identifies the strongest normalization, $1-\exp(-C)$ at capacity $C$. The two ratios bound how many observations of each kind the rule can spend before accumulating a given amount of evidence.

\subsection{The experiment}
Use the natural order on real scores, or fix a Borel isomorphism of the standard Borel observation space to a Borel subset of $[0,1]$. A \emph{rank statistic} observes ordered sample memberships, including tie groups. At sizes $n,m\ge1$ the clean data are $z=(X_1,\ldots,X_n,Y_1,\ldots,Y_m)$. Let $B(z;u,v)$ allow replacement of at most $\lfloor nu\rfloor$ first-sample and $\lfloor mv\rfloor$ second-sample values, where $0\le u,v\le1$. Replacements may use both complete samples. Under the null the pooled observations are exchangeable at each pair of sizes under consideration. For exponents the alternative law is $P^n Q^m$, with independent samples and independent observations within each sample.

A test $\phi$ is a probability of rejection using private randomization after reporting. For null radii $(u_0,v_0)$ and alternative radii $(u_1,v_1)$ write
\begin{align}
 \alpha_{n,m}(\phi)&=\sup_H\E_{H^n H^m}\sup_{w\in B(z;u_0,v_0)}\phi(w),\label{eq:size}\\
 \beta_{n,m}(\phi)&=\E_{P^n Q^m}\sup_{w\in B(z;u_1,v_1)}(1-\phi(w)).\label{eq:miss}
\end{align}
The converse uses only iid nulls in \eqref{eq:size}. We use completed probability spaces for suprema of Borel functions over Borel relations. The proposed rank tests have finite ranges at fixed sizes.

For $\rho>0$, with natural logarithms and relative entropy $D$, define
\begin{align}
 J_\rho(R,S)&=D(R\Vert M)+\rho D(S\Vert M),\qquad M=(R+\rho S)/(1+\rho),\label{eq:JS}\\
 \JJ_\rho^{e,f}(P,Q)&=\inf_{\TV(R,P)\le e,\ \TV(S,Q)\le f} J_\rho(R,S).\label{eq:robust}
\end{align}
Radii exceeding one are harmless. We use $J_\infty(R,S)=D(R\Vert S)$. The normalization is per observation of the first sample. Limits and almost sure assertions are along deterministic sequences $(n,m(n))$ on two infinite sample streams. A statistic valid in null mean has expected supremum over admissible reports at most one under every iid null, at the specified sizes and null budgets.

\begin{theorem}[Optimal robust testing and evidence]\label{thm:main}
There is a nonnegative rank statistic $E_{n,m}(w;u,v)$ with
\begin{equation}\label{eq:global}
 \E_0\sup_{n,m\ge1}\ \sup_{0\le u,v\le1}\ \sup_{w\in B(z;u,v)}
                       E_{n,m}(w;u,v)\ \le\ 1 .
\end{equation}
Sizes refer to prefixes of two streams. One may restrict the supremum to the pairs of sizes where the null holds.

Let $n\to\infty$, $m/n\to\rho\in(0,\infty)$ and let the four radii, possibly size dependent, converge. Write $e=\lim(u_0+u_1)$ and $f=\lim(v_0+v_1)$.
\begin{enumerate}
\item Under the alternative, almost surely,
\begin{equation}\label{eq:growth}
 \frac1n\log\inf_{w\in B(z;u_1,v_1)}E_{n,m}(w;u_0,v_0)
 \ \longrightarrow\ \JJ_\rho^{e,f}(P,Q).
\end{equation}
Every nonnegative statistic valid in null mean at each deterministic size after replacements has limsup at most this value, even with access to all observations.
\item For $a>0$, except when $P\perp Q$ and $a=\JJ_\rho^{e,f}(P,Q)$, the largest miss exponent among tests with
$\liminf -n^{-1}\log\alpha_{n,m}\ge a$ is
\begin{equation}\label{eq:exponent}
 I_\rho(a)=\inf_{\JJ_\rho^{e,f}(A,B)\le a}
                \{D(A\Vert P)+\rho D(B\Vert Q)\}.
\end{equation}
Rejecting when $E_{n,m}(w;u_0,v_0)\ge \exp(na)$ attains this value. For every competitor the upper bound holds for the limsup of $-n^{-1}\log\beta_{n,m}$.
\item For $e+f<1$ or $P\not\perp Q$ the optimal miss exponent at any fixed level $0<\alpha<1$ equals
\begin{equation}\label{eq:stein}
 I_\rho(0)=\inf_{\TV(A,B)\le e+f}\{D(A\Vert P)+\rho D(B\Vert Q)\}.
\end{equation}
Use threshold $1/\alpha$. The converse allows $\limsup\alpha_{n,m}<1$.
\end{enumerate}
In each stated regime the miss exponent is positive precisely when $\JJ_\rho^{e,f}(P,Q)>a$, using $a=0$ in the fixed-level case.
\end{theorem}

The threshold $1/\alpha$ covers continuous inspection, including inspection of the reference size and replacement budget. The miss exponents compare performance at a specified pair of sizes.

\subsection{Prior work}
Barni and Tondi \cite[Section VI, Theorem 5 and (82)--(83)]{BT} minimize a generalized Jensen--Shannon discrepancy over modified training types in a finite-alphabet source identification game. Tondi, Merhav and Barni \cite[Theorems 2--3]{TMB} derive error exponents for distortion under both hypotheses in a known-source detection game. These are direct antecedents of the budget addition and information minimization here. Schrab and Kim \cite{SK} give robust kernel tests and separation guarantees under data corruption. In the clean two-sample setting Zhu et al.\ \cite[Theorems 9--10]{Zhu} and Grootveld et al.\ \cite[Theorems 4--5]{Groot} treat the fixed-level exponent. Ramdas \cite[Theorems 2.3 and 4.3]{Ramdas} develops universal log-optimal betting with clean samples. His Corollary~9.12 gives growth rates along predictable allocations with a given limiting proportion. Section~12 raises data-adaptive allocation between the two streams. Theorem~\ref{thm:active} and Corollary~\ref{cor:allocation} answer this question for minimum time to rejection, including the case of revised data. Theorem~\ref{thm:main} gives a common rank procedure for four replacement budgets, with a full-observation converse and simultaneous validity under exchangeability.

Garivier and Kaufmann \cite[Theorem 1]{GK} characterize the information allocation in fixed-confidence best-arm identification. Hsu and Shekhar \cite[Theorem 1]{Hsu} select among sources of paired observations for sequential nonparametric two-sample testing. Our sampling unit is one observation from a chosen side of a chosen comparison. We give the sharp asymptotic cost for testing equality with revisions under both hypotheses. Our proof uses the concavity characterization of the less noisy order \cite[Proposition 2]{MP} and the classical bounds on binary capacity-achieving proportions \cite[Theorem 1]{KM}.

For conformal prediction, Scholten and G\"unnemann \cite[Theorems 4--6]{SG} certify majority prediction sets under poisoning. Alami, Zakharia and Ben Taieb \cite[Theorem 2.6]{Alami} construct a set-preserving conversion of conformal p-values to e-values. Gazin, Blanchard and Roquain \cite[Propositions 2.2--2.3]{GBR} identify the joint rank law. Song, Jin and Cand\`es \cite[Theorems 5.4 and 5.6]{SJC} use that law to bound false discovery proportions across thresholds in a batch. Here the testing unit is an entire monitored stream. Earlier work \cite{EA,EV,EM} counts batch rank failures and optimizes mixed testing rules from given marginal evidence. We construct the evidence itself and determine the best attainable rates.

\section{A clipping identity}

Write $H_t(P,Q)=\sup_C(tQ(C)-P(C))$ for $0<t\le1$. In densities this is $\int(tq-p)_+$. The following form of least favorable clipping, in the tradition of Huber and Strassen \cite{HS}, separates the cost of contamination from the rank scan.

\begin{lemma}[A common least favorable pair]\label{lem:clip}
For $0<\rho\le\infty$ the infimum in \eqref{eq:robust} is attained and equals
\begin{align}
 &\int_0^1 \frac{\rho}{t(t+\rho)}[H_t(P,Q)-e-tf]_+\dd t \notag\\
 &\qquad+\int_0^1\frac{\rho}{t(1+\rho t)}[H_t(Q,P)-f-te]_+\dd t .\label{eq:clip}
\end{align}
Use the limiting kernels $1/t$ and $1/t^2$ at infinity. The same pair minimizes for every $\rho$. The value is zero precisely when $\TV(P,Q)\le e+f$.
\end{lemma}

\begin{proof}
For the unperturbed pair the integrand of \eqref{eq:JS} is $q\,g(p/q)$, with $g(1)=g'(1)=0$ and $g''(t)=\rho/[t(t+\rho)]$. For $\rho=\infty$ take $g(t)=t\log t-t+1$. Integrate the second derivative twice from one, using $g''(t)(t-p/q)_+$ below one and $g''(s)(p/q-s)_+$ above one. Substitute $s=1/t$ in the latter integral. Homogeneity gives the formula for densities $p,q$ also at zero, by one-sided limits. Any perturbation of size $(e,f)$ decreases $H_t$ by at most $e+tf$, proving the lower bound.

If the balls meet, use a common point on the segment from $P$ to $Q$. With both radii zero use $(P,Q)$ itself. In the remaining case choose the largest roots $0\le l,h<1$ such that
\[
 H_l(P,Q)=e+lf,\qquad H_h(Q,P)=f+he.
\]
For the first equation the difference is convex and positive at one. It is negative near zero if $e>0$. If $e=0$ and the difference is positive for every $t>0$, set $l=0$. Use the same convention for $h$. On $\{p<lq\}$ set
\[
 (r,s)=(p,q)+(e,-f)(lq-p)/(e+lf).
\]
On $\{q<hp\}$ use $(r,s)=(p,q)+(-e,f)(hp-q)/(f+he)$. Leave the rest unchanged. For $l=0$ we have $e=0$ and $Q\{p=0\}\ge f$ by dividing by $t$ and taking the limit. Remove $Q$-mass $f$ proportionally on $\{p=0\}$ instead. Use the reversed rule at $h=0$.

These densities are nonnegative, integrate to one, and move the prescribed masses. On the low region $r=ls$ and on the high region $s=hr$. Thus for $t\le l$ we have $H_t(R,S)=0$, while for $l<t\le1$ the low region contributes its original positive-part integral less $e+tf$ and the high region contributes zero. The reversed identity follows in the same way. The zero test in the statement follows by continuity near $t=1$.
\end{proof}

For a positive integer $L$ define $J_{\rho,L}^{e,f}$ by replacing the first positive-part integral in \eqref{eq:clip} by the maximum of its \emph{signed} integral from $j/L$ to one, $1\le j\le L$, and likewise for the second. For dyadic $L\uparrow\infty$ these quantities increase to $\JJ_\rho^{e,f}$ since each signed factor is positive on a terminal interval, if anywhere. Restricted to a fixed finite partition the truncated formula is continuous in cell probabilities, radii and $0<\rho\le\infty$. It increases under refinement, and also as $\rho$ increases.

\section{The finite rank scan}

With $N=n+m$, choose $K=K_n\to\infty$ with $K_n\log(n+1)=o(n)$, and dyadic $L=L_n\to\infty$. For instance take $K_n=\lceil\log_2(n+1)\rceil$ and $L_n$ the next power of two at least $K_n$. For an interval partition $\pi$ let $p_\pi,q_\pi$ be the two empirical frequency vectors. Define
\begin{align}
 S_{n,m}(w;u,v)&=\max_{\pi:\,|\pi|\le K}
     J_{m/n,L}^{u,v}(p_\pi,q_\pi),\label{eq:scan}\\
 W_{n,m}(w;u,v)&=\exp\{n S_{n,m}(w;u,v)\}/(N+1)^{2K+1}.\label{eq:W}
\end{align}
The maximum uses only cuts between distinct consecutive pooled values. In particular the rank statistic is computable even when only ties and the two membership counts in each tie group are retained. Empty bins can be dropped. For Theorem~\ref{thm:main} take
\begin{equation}\label{eq:E}
 E_{n,m}=W_{n,m}/[n(n+1)m(m+1)] .
\end{equation}
Optimization over $K$ and $L$ is also possible as explained below.

\begin{lemma}[Simultaneous calibration]\label{lem:rank}
At each pair of sizes,
\[
 \sup_{u,v}\sup_{w\in B(z;u,v)} W_{n,m}(w;u,v)
 \ \le\ Z_{n,m}:=
 \max_{\pi:\,|\pi|\le K}
 \frac{\exp\{n J_{m/n}(p_\pi(z),q_\pi(z))\}}{(N+1)^{2K+1}},
 \qquad \E_0 Z_{n,m}\le1 .
\]
\end{lemma}
\begin{proof}
A replacement changes one empirical measure in total variation by at most the reciprocal sample size. Apply \eqref{eq:robust} on the same interval partition of clean and reported observations. This also covers cut points selected after replacement.

Condition on the clean pooled multiset. At most $(N+1)^K$ consecutive partitions occur. For bin sizes $s_i$ the probabilities of the first-sample counts $a_i$ are $\prod_i\binom{s_i}{a_i}/\binom{N}{n}$. They are bounded by
\[
 (N+1)\exp\Big\{\sum_i s_i h(a_i/s_i)-N h(n/N)\Big\}
 =(N+1)\exp\{-nJ_{m/n}(p_\pi,q_\pi)\},
\]
where $h$ is binary entropy. These binomial bounds follow by evaluating the probability at a binomial mode with success probability equal to the observed fraction. There are at most $(N+1)^K$ count vectors. Sum the bounds on the weighted probabilities.
\end{proof}

Summing with \eqref{eq:E} proves \eqref{eq:global}. The same proof permits selecting the mesh $L$ freely, and taking the maximum over $K$ with an additional denominator $K(K+1)$ in each term. In particular, the guarantee holds for an unbounded number of looks and for budgets proposed after inspection as long as each reported guarantee covers the edits made.

\begin{proposition}[Computation]\label{prop:dp}
After sorting, \eqref{eq:scan} takes $O(L^2KN^2)$ arithmetic and logarithm operations and $O(N^2+KN)$ space.
\end{proposition}
\begin{proof}
Fix the two lower integration endpoints. The budget penalties are independent of the partition. For a candidate block with proportions $p,q$ the remaining score is the sum of the integrals of $(tq-p)_+$ and $(tp-q)_+$ against their respective kernels on the two intervals. Each has at most one breakpoint and elementary logarithmic primitives. Use prefix counts to compute this block score $c(i,j)$ for tie groups $i+1,\ldots,j$. With $D(0,0)=0$ and other infeasible entries $-\infty$, compute
\[
 D(k,j)=\max_{0\le i<j}\{D(k-1,i)+c(i,j)\}.
\]
Take the best terminal value for $k\le K$, subtract the penalties and maximize over endpoint pairs. This interchanges finite maxima.
\end{proof}

\section{Achievability on general sample spaces}

Use once and for all nested finite interval partitions $\pi_j$ generating the Borel sets, for instance dyadic partitions after a monotone map to $[0,1]$. Write $A_j$ for the vector induced by a law $A$. For each $A,B$,
\begin{equation}\label{eq:limit}
 J_{\rho,2^j}^{e,f}(A_j,B_j)\ \uparrow\ \JJ_\rho^{e,f}(A,B).
\end{equation}
Indeed each $H_t$ on the partitions increases to $H_t$ on the space since the generating algebra approximates any event in $A+B$ measure. First keep the lower integration endpoints fixed and then let the mesh increase.

Put $e_n=u_0+u_1$, $f_n=v_0+v_1$. On every fixed partition $\pi_j$ and for sufficiently large $n$, every alternative report $w$ satisfies
\begin{equation}\label{eq:add}
 S_{n,m}(w;u_0,v_0)\ge
 J_{m/n,2^j}^{e_n,f_n}(p_{\pi_j}(z),q_{\pi_j}(z)).
\end{equation}
In each signed integral the additional subtractions bound the reduction of $H_t$ under the alternative edits. Dropping empty reported bins preserves all terms. By the strong law, continuity on this partition, and \eqref{eq:limit}, the liminf in \eqref{eq:growth} is at least the asserted value. This reasoning applies to any $m/n\to\rho\in(0,\infty]$ with $m\le n^3$ since the log penalty divided by $n$ vanishes.

For a miss at a threshold with normalized logarithm tending to $a$, the right side of \eqref{eq:add} must be at most $a+o(1)$. For a fixed partition with $d$ bins the type pair $p,q$ has probability at most
\[
 \exp\{-nD(p\Vert P_j)-mD(q\Vert Q_j)\}.
\]
Indeed the probability under the two empirical laws is at most one. There are at most $(N+1)^{2d}$ pairs. Minimizing over admissible pairs and taking subsequences in the finite simplices shows that the lower miss exponent is at least
\begin{equation}\label{eq:finite}
 \inf_{J_{\rho,2^j}^{e,f}(p,q)\le a}\{D(p\Vert P_j)+\rho D(q\Vert Q_j)\}.
\end{equation}
At $\rho=\infty$ require $q=Q_j$ and omit the second summand. This follows by lower semicontinuity and the divergence of $m/n$.

We record why these bounds converge to the full variational answer. They increase by data processing. Suppose their limit is finite. Choose minimizers at successive refinements, and pass to a diagonal subsequence whose coarsenings converge at every fixed level. The consistent limiting masses on the generating algebra define probability laws. Indeed, if the entropies relative to $P$ on finite partitions are bounded by $C$, the assigned mass of an algebra event $F$ is bounded by
\[
                \frac{C+\log 2}{\log(1/P(F))}
                \qquad(0<P(F)<1)
\]
by binary data processing, and is zero at $P(F)=0$. This proves continuity at the empty set. The second law is treated identically. The extended laws satisfy the full constraint by \eqref{eq:limit}. Their cost is the increasing limit of their partition costs, by the relative entropy variational formula restricted to bounded simple functions from the generating algebra. To see the restriction, approximate bounded measurable functions in the sum of the two relevant measures, keeping the same uniform bound. Thus the limit equals \eqref{eq:exponent}, with $B=Q$ at infinity. A limit of zero would force both limiting laws to equal $P,Q$, proving the positivity criterion. Lemma~\ref{lem:clip} gives \eqref{eq:stein} at $a=0$.

\section{A converse for tests observing all values}

We give details of the experiment comparison. Fix laws $A,B,R,S$ with
\[
 \TV(A,R)<e,\qquad\TV(B,S)<f,
\]
requiring equality of the corresponding laws for a zero radius. Couple $A,R$ maximally at each of $n$ coordinates and $B,S$ maximally at each of $m$ coordinates, with independent couplings. A maximal coupling uses the overlap of the two densities with respect to their sum, and draws from the disjoint remainders otherwise. The paired datasets $Z,Z'$ have laws $A^n B^m$ and $R^n S^m$. Except with probability exponentially small in $\min(n,m)$, they have a common report
\begin{equation}\label{eq:overlap}
              w\in B(Z;u_1,v_1)\cap B(Z';u_0,v_0).
\end{equation}
Indeed the two binomial mismatch counts are below their respective sums of integer budgets with that probability by the strict slack, or vanish identically. Split the mismatches between the two reports in index order.

For $0<\rho<\infty$ put $M=(R+\rho S)/(1+\rho)$. Under $R^n S^m$ the log likelihood against $M^nM^m$ exceeds $n(J_\rho(R,S)+\delta)$ with exponentially small probability for each fixed $\delta>0$. The single-coordinate log likelihoods have finite means and are bounded above. Their log moment generating functions thus have the corresponding right derivatives at zero, so the assertion follows by exponential Markov bounds. For $\rho=\infty$ we use $B=Q$, $M=S$. When $D(R\Vert S)<\infty$ the ordinary law of large numbers gives an $o(1)$ exceptional probability, exponential if $dR/dS$ is bounded.

\begin{proof}[Proof of the converses in Theorem~\ref{thm:main}]
For growth, take $A=P$, $B=Q$. By \eqref{eq:overlap} the worst alternative evidence is at most the largest null-report evidence at $Z'$ when the coupling succeeds. If the latter has mean at most one under $M^nM^m$, its chance under $R^n S^m$ of exceeding $\exp(n(J_\rho(R,S)+2\delta))$ is exponentially small, by the likelihood bound and Markov's inequality. Borel--Cantelli proves the upper bound for each trial pair. We may take a countable approximating sequence approaching the infimum since mixing $(R,S)$ slightly with $(P,Q)$ gives the required slack by convexity of total variation and joint convexity of $J_\rho$. The mixing cost is finite since $J_\rho\le(1+\rho)h(1/(1+\rho))$.

For the positive exponent constraint take any $A,B$ of finite cost in \eqref{eq:exponent} with $\JJ_\rho^{e,f}(A,B)<a$. Choose a strict trial pair $R,S$ with $J_\rho(R,S)<a$ by the same mixing argument. The likelihood comparison now shows that the largest null-report rejection probability at $Z'$ tends to zero in mean under $R^n S^m$. Bound its expectation on the likelihood event by $\exp(n(J_\rho+\delta))\alpha_{n,m}$, and by one on its complement. Consequently the largest miss probability at $Z$ has mean tending to one under $A^n B^m$. Under the latter law the log likelihood against $P^n Q^m$, divided by $n$, converges in probability to the cost in \eqref{eq:exponent}. Restrict to log likelihood at most $n$ times that cost plus $n\delta$ and change measure back. This bounds the upper miss exponent by the cost. 
For $P\not\perp Q$, let $C$ be the normalized common part, of finite entropy relative to both laws. Mix $(A,B)$ with $(C,C)$ by a proportion tending to zero. The information falls strictly below any positive boundary by joint convexity of \eqref{eq:robust}, and the limiting upper cost is at most the original cost. For $P\perp Q$ every finite-cost pair is mutually singular and has the same robust information by \eqref{eq:clip}. This proves the second assertion outside the stated exception.

At fixed level use any finite-cost pair $A,B$ with $\TV(A,B)\le e+f$. If $e+f=0$ use $R=S=A=B$. Otherwise, by the same common-part mixing one may require strict inequality between the distance and $e+f$. When the laws are singular and $e+f<1$ there is no such finite-cost pair. On the segment between $A,B$ choose $R=S$ at the fraction $e/(e+f)$ from $A$ towards $B$. Now the comparison law itself is an iid null, and \eqref{eq:overlap} gives expected worst miss at least $1-\alpha_{n,m}-o(1)$ under $A^n B^m$. The same change of measure proves \eqref{eq:stein}.
\end{proof}

\begin{proposition}[The singular boundary]\label{prop:singular}
Suppose $P\perp Q$. Put $k=\lfloor nu_0\rfloor+\lfloor nu_1\rfloor$, $l=\lfloor mv_0\rfloor+\lfloor mv_1\rfloor$, and
\[
 c_{n,m}=\max_{0\le p\le1}
 \Prb\{\operatorname{Bin}(n,p)\ge n-k\}
 \Prb\{\operatorname{Bin}(m,p)\le l\}.
\]
For tests allowed a separating set for $P,Q$, the least worst miss at size $\alpha$ as in \eqref{eq:size} is $(1-\alpha/c_{n,m})_+$. In particular, at the excluded positive boundary in Theorem~\ref{thm:main} the optimal full-data miss exponent is infinite.
\end{proposition}
\begin{proof}
Take $C$ with $P(C)=1,Q(C)=0$. Signal with probability $\min(1,\alpha/c_{n,m})$ when at least $n-\lfloor nu_1\rfloor$ first records and at most $\lfloor mv_1\rfloor$ second records lie in $C$. The alternative always qualifies, and under an iid null the event can be reached only on the count event defining $c_{n,m}$. Conversely draw an iid null of law $pP+(1-p)Q$ at a maximizing $p$. Conditional on its membership labels on that event, retain all first records in $C$ and all second records outside $C$, and independently resample the others from the desired alternative. This yields $P^nQ^m$ and permits a common report by splitting the mismatches. Thus $\alpha\ge c_{n,m}(1-\beta_{n,m})$.

If $a=\JJ_\rho^{e,f}(P,Q)>0$, then $e+f<1$. The binomial type bound gives
\[
 c_{n,m}\le (n+1)(m+1)
 \exp\{-n\JJ_{m/n}^{k/n,l/m}(\delta_1,\delta_0)\}.
\]
Indeed minimizing the sum of two weighted Bernoulli divergences over $p$ gives \eqref{eq:JS} for the two success probabilities in their prescribed intervals. The information has liminf at least $a$ by truncating \eqref{eq:clip} before passing to the limit. Thus the deterministic count test has admissible size exponent and zero miss.
\end{proof}

\section{An arbitrarily large comparison sample}

For an exceptionally long stream the factor $m(m+1)$ and the rank scan penalty can both be exponentially costly on the scale $n$. We remove this dependence. The median used here can require many subsets. Theorem~\ref{thm:fast} gives a direct alternative with the same guarantees.

\begin{theorem}[Unbalanced samples]\label{thm:unbalanced}
One modification of \eqref{eq:E} preserves all assertions of Theorem~\ref{thm:main} and, if $P,Q$ are mutually absolutely continuous, extends them to $m/n\to\infty$. The information then equals
\[
 \inf_{\TV(R,P)\le e,\ \TV(S,Q)\le f}D(R\Vert S),
\]
and the miss exponent at $a\ge0$ is
\[
 I_\infty(a)=\inf\{D(A\Vert P):\JJ_\infty^{e,f}(A,Q)\le a\}.
\]
The information and exponent can take value $+\infty$. Interchanging the samples gives the other unbalanced limit with normalization by the smaller sample size.
\end{theorem}

\begin{proof}
Use half of \eqref{eq:E} for $m\le n^3$. For $m>n^3$ set $l=n^3$, $\Delta=n^{-1/2}$, $\gamma=n/(n+1)$. Form the lower median $U_m$ over the $\binom ml$ subsets $I$ of the second sample of
\[
 W_{n,l}\big((w_X,w_{Y,I});u,\min(1,v+\Delta)\big).
\]
Our modified statistic for these $m$ is
\begin{equation}\label{eq:median}
          \frac{(U_m/4)^\gamma}{2n(n+1)^2}.
\end{equation}
For any edit pattern at most a quarter of the subsets exceed the enlarged fraction of second-sample edits. Indeed the sample proportion in uniform sampling without replacement has variance at most $1/(4l)$, and $1/(4l\Delta^2)\le1/4$. At least a quarter of the subsets therefore attain a value at least $U_m$ while respecting the enlarged fraction. By Lemma~\ref{lem:rank},
\[
 U_m/4\le V_m:=\binom ml^{-1}\sum_{|I|=l} Z_{n,l}(X,Y_I)
\]
on the clean data, simultaneously for every report and budget.

For fixed $n$ the averages $V_m$ are a reverse martingale under the null. On any finite range condition on the first sample, the unordered first $m$ second observations and the ordered second observations beyond $m$ up to the last size. When one more record is forgotten the resulting subset average is $V_{m+1}$ by exchangeability. The maximal inequality in reverse order gives $\Prb_0(\sup_{m\ge l}V_m>x)\le 1/x$, by passing through finite ranges. Hence $\E_0\sup V_m^\gamma\le1/(1-\gamma)=n+1$. Summing \eqref{eq:median} over $n$ costs at most $1/2$ in mean. This proves the simultaneous bound.

If the worst alternative median falls below a threshold, at least one quarter of clean subsets admit a corresponding miss at that threshold for $W_{n,l}$ with both second-sample radii increased by $\Delta$ and capped at one. Under the alternative a uniform subset has law $Q^l$, independently of $X$. Thus the miss probability is bounded by four times the preceding finite-partition bound at size $(n,l)$. The shifts and normalization in \eqref{eq:median} do not change the limiting log threshold per first observation. This proves achievability of $I_\infty(a)$. For the growth lower bound take a trial level strictly below the information. The finite-partition proof gives a positive miss exponent there, so Borel--Cantelli applies. At zero information use the deterministic lower bound from the denominators of \eqref{eq:W} and \eqref{eq:median}.

We detail the converse when the larger sample has no fixed upper growth rate. Growth uses $A=P$, and positive-exponent testing allows any $A$ with $D(A\Vert P)<\infty$. Always take $B=Q$. Given feasible $R,S$ with finite $D(R\Vert S)$, slack in the two positive radii can be achieved with arbitrarily small additional divergence. For $e>0$ choose $R'$ with bounded density against $Q$ within distance strictly less than $e$ of $A$, by truncating and normalizing $dA/dQ$. If $e=0$ take $R'=A$. For $f>0$ take $S'=(1-\eta)Q+\eta R'$ with $0<\eta<\min(f,1)$. Otherwise take $S'=Q$. Unless both radii are zero these choices have finite $D(R'\Vert S')$. Mix the two pairs by a small proportion and use joint convexity. The zero radii require no slack. The likelihood comparison with $M=S$ now applies, using just $n$ coordinates. For almost sure upper growth when $dR/dS$ is unbounded, the likelihood exceeds the trial level only finitely often on a single infinite iid coupling of $P$ and $R$, by the strong law. Couple the second samples with each other iid at every length. The mismatch exceptional probabilities and the Markov bounds on the likelihood-good event are summable as before. For zero radii with $D(P\Vert Q)=\infty$ there is no upper bound to prove.

For the miss exponent, on the alternative side the change of measure from $A^nQ^m$ to $P^nQ^m$ likewise involves just $n$ coordinates. If $a>0$, the boundary can be approached from below by mixing $A$ with a truncation of $Q$ having bounded density against $P$ and divergence against $Q$ less than $a$. Such a law is $Q$ conditioned on $\{dQ/dP\le C\}$ for large $C$. For $a=0$ and $e+f>0$ the same truncation can be chosen within distance $e+f$ strictly of $Q$, giving the required slack for the common null. If $e+f=0$, use $A=Q$ whenever the cost is finite. This completes the converses.
\end{proof}

The median argument needs exchangeability through the last observed size on each finite range. With a single fixed design one can omit the size-spending weights and use the corresponding fixed-size mean bound directly.

\section{Conformal scores and simultaneous false discoveries}

Suppose scores are fixed by an independent training sample and take larger values for less typical observations. Conditional on that training, assume exchangeability of clean scores in each null stream. With no ties the split conformal p-values
\[
                  p_j=\frac{1+\#\{i:X_i>Y_j\}}{n+1}
\]
alone suffice to compute the rank scan. They tell how many second-sample observations occur in every gap of the ordered first sample. Inside a gap all membership labels are identical, so the ordered membership list is recovered. With ties, retain the pooled tie groups or use continuous secondary marks. The replacement budgets concern the underlying scores. If a fitted model changes, all resulting score changes count.

\begin{corollary}[False discoveries over all inspections]\label{cor:FDR}
Consider $d$ streams with arbitrary dependence, possibly sharing calibration data. For each stream fix in advance \eqref{eq:E} or the modification in Theorem~\ref{thm:unbalanced} or~\ref{thm:fast}, and take any current valid report from the chosen procedure. Call the resulting value $E_i$. At each inspection report any subset $S$ satisfying
\[
                    E_i\ge d/(\alpha |S|)\quad (i\in S)
\]
when $S\ne\varnothing$. If $I$ is the set of null streams, then
\[
       \E\sup_{\text{inspections}}
       \frac{|S\cap I|}{|S|\vee1}\ \le\ \alpha |I|/d .
\]
This includes arbitrary choices of times, budgets covering the edits, and mixtures of the evidence with fixed weights from independently trained models whose conditional null assumptions hold jointly given training.
\end{corollary}
\begin{proof}
For each null stream use the corresponding supremum $Z_i$ in \eqref{eq:global}, or the mixture of its model-specific suprema. At every inspection the displayed proportion is at most $(\alpha/d)\sum_{i\in I} Z_i$. Take expectations. This uses the self-consistency argument of e-BH \cite{WR} with an integrable maximum replacing each endpoint.
\end{proof}

The numerator counts falsely flagged streams. Within a flagged stream no individual label is classified by this result. The running maxima have finite mean by design, so one stream revealing another's future has no effect on the proof. The distinction matters for local e-processes controlled only at local stopping times \cite{EM}.

\subsection{A calibration calculation}
Suppose a binary audit score equals one with probabilities $0.2$ and $0.6$. Allow $0.05$ of the first sample and $0.025$ of the second sample to be changed under either hypothesis. Then $e=0.1$, $f=0.05$. At equal sizes the worst limiting rate is
\[
 2h(0.425)-h(0.30)-h(0.55),
\]
by moving the two probabilities as close together as the balls permit. In a fixed binary partition, one can omit the interval search and take the continuous clipping optimum. Only $n+1$ first-sample counts are possible conditional on the pooled binary count. Thus the factor $(N+1)^{2K+1}$ in \eqref{eq:W} can be replaced here by $(N+1)(n+1)$. One can also use the conditional hypergeometric tail of any fixed ordering of the count outcomes and take the largest p-value over feasible clean tables for a single audit. For this example the optimal first-side proportion in \eqref{eq:capacity} is approximately $0.506660$ and the capacity is $0.032359$ nats per draw. All rate statements use fixed clean laws as sample sizes grow.

\section{One rank partition at every sample size}

The scan can use all its computation on finding a favorable partition. For optimal exponents it suffices to put the cuts at approximate quantiles. This also removes the enumeration of subsets for an arbitrarily large comparison sample.

Take $K=\lceil\log_2(n+1)\rceil$. Give each reported first observation mass $1/(2n)$ and each second observation mass $1/(2m)$. In rank order, pack consecutive tie groups into bins of mass at most $2/K$, starting a new bin when the next group would exceed this bound. Place any heavier group alone. Two consecutive bins have combined mass greater than $2/K$, so at most $K$ bins occur. Write $p,q$ for the two reported frequency vectors on these bins. Set
\[
 l=\min(m,n^3),\qquad
 d_{n,m}=\ind_{\{m>n^3\}}\sqrt{K/l},\qquad
 F=\frac{\exp\{n\JJ_{l/n}^{u,v+d_{n,m}}(p,q)\}}{(n+l+1)^{2K+1}}.
\]
With $\gamma=n/(n+1)$ define
\begin{equation}\label{eq:fast}
 \widehat E_{n,m}(w;u,v)=
 \begin{cases}
 F/[2n(n+1)m(m+1)] & (m\le n^3),\\
 (F/2)^\gamma/[2n(n+1)^2] & (m>n^3).
 \end{cases}
\end{equation}

\begin{theorem}[One partition and no subsampling]\label{thm:fast}
The statistic \eqref{eq:fast} satisfies the simultaneous bound, growth law and testing conclusions of Theorems~\ref{thm:main} and~\ref{thm:unbalanced} in their respective regimes. Its evaluation takes $O(N\log N)$ comparisons, arithmetic and logarithm operations and $O(N)$ space, where $N=n+m$.
\end{theorem}

\begin{proof}
The first branch uses Lemma~\ref{lem:rank}, since the untruncated robust information on any reported partition is bounded by the clean envelope. For the second branch fix the data and any report. On its partition, choose a uniform $l$-subset of the clean second sample. If $q^0,q^I$ are the clean full and subset frequencies, then
\[
 \E_I\TV(q^I,q^0)
 \le \tfrac12\sqrt{K\sum_j\operatorname{Var}_I(q^I_j)}
 \le \tfrac12\sqrt{K/l}.
\]
The second inequality follows from the hypergeometric variance. On at least half the subsets $q^I$ is within $v+d_{n,m}$ of $q$. On each such subset $F\le Z_{n,l}(X,Y_I)$ on this same partition, with empty bins omitted. Hence $F/2\le V_m$ for the clean reverse martingale of Theorem~\ref{thm:unbalanced}. Its maximal inequality applies to all reports at once, since $V_m$ is independent of their choice. This proves \eqref{eq:global}.

For any fixed interval partition $\pi$ with $d$ cells, assign each reported bin to one cell that it meets on the reported data, in increasing order. A bin split by $\pi$ cannot be a single tie group. At most $d-1$ bins can be split, so the grouped frequencies differ from the reported $\pi$-frequencies by at most $r_n=4(d-1)/K$ in total variation on each side. In particular, for every alternative report, writing $p_\pi^0,q_\pi^0$ for the clean frequencies, we have
\begin{align}
 H_t(p,q)-u_0-t(v_0+d_{n,m})
 &\ge H_t(p_\pi^0,q_\pi^0)-(e_n+r_n)-t(f_n+r_n+d_{n,m}) .
 \label{eq:round}
\end{align}
The same bound holds with the two samples and their radii interchanged. Indeed, grouping can only decrease $H_t$, and the edits cost at most $u_1+tv_1$ on $\pi$.

Use \eqref{eq:round} in \eqref{eq:clip} and truncate from below on every fixed $\pi_j$ as in \eqref{eq:add}. The additional radii vanish, the log penalties are $o(n)$, and $\gamma\to1$. The argument through \eqref{eq:finite} now applies. For clarity, when $m>n^3$ the information uses $l/n=n^2$ but the empirical second frequencies use all $m$ observations. On a fixed partition their distance from $Q_j$ exceeds $n^{-1/2}$ with probability at most $2d\exp(-2m/(nd^2))$ by the coordinatewise Hoeffding bound. Outside this event count only the first-sample types and allow the second vector anywhere in that shrinking ball. This gives \eqref{eq:finite} at infinity with no factor depending polynomially on $m$. The strong law gives the growth lower bound directly, and the full-data converses apply unchanged.

After a sort, a single pass forms the bins. Sorting their likelihood ratios locates the affine pieces of each equation in Lemma~\ref{lem:clip}. Running sums of the two masses give the roots in a further linear pass, including the zero-root cases. Evaluate \eqref{eq:JS} on the resulting pair.
\end{proof}

\section{How channel quality changes the optimal sample counts}

For a binary-input channel with output laws $R,S$ let
\begin{equation}\label{eq:channel}
 G(x)=xD(R\Vert M_x)+(1-x)D(S\Vert M_x),\qquad
 M_x=xR+(1-x)S,\qquad 0<x<1.
\end{equation}
The endpoint values are zero by $G(x)\le h(x)$. Write $C_G=\max_x G(x)$ for capacity and $\lambda_G$ for its maximizer, choosing $1/2$ for a constant channel. A channel $G_1$ is less noisy than $G_0$ if every auxiliary variable upstream of the input has at least as much mutual information with output 1 as with output 0. Equivalently $G_1-G_0$ is concave \cite[Proposition 2]{MP}. Indeed the difference of the two auxiliary informations is the Jensen gap for $G_1-G_0$ applied to the conditional input probabilities. A binary auxiliary variable suffices to test concavity.

\begin{theorem}[Sharp comparison of capacity-achieving probabilities]\label{thm:channel}
Let $G_1$ be less noisy than $G_0$, with $C_0=C_{G_0}>0$. Set $C_1=C_{G_1}$ and $\lambda_i=\lambda_{G_i}$. Then, coordinatewise,
\begin{equation}\label{eq:priority}
 \frac{(\lambda_1,1-\lambda_1)}{1-\exp(-C_1)}
 \ \le\ \frac{(\lambda_0,1-\lambda_0)}{1-\exp(-C_0)},\qquad
 \frac{(\lambda_1,1-\lambda_1)}{C_1}
 \ \le\ \frac{(\lambda_0,1-\lambda_0)}{C_0}.
\end{equation}
Both inequalities apply if $H_t$ in each direction is at least as large for channel 1 as for channel 0 for every $0<t\le1$.

The first normalization is sharp. A positive function $f$ on $(0,\log2]$ can replace $1-\exp(-C)$ in the first inequality for all such less noisy comparisons of positive capacities if and only if $f(C)/(1-\exp(-C))$ is nondecreasing. Necessity already holds for finite output alphabets with the weaker channel obtained by merging outputs.
\end{theorem}

\begin{proof}
For densities $r,s$ against a common measure, differentiation on compact subintervals of $(0,1)$ gives
\begin{equation}\label{eq:curvature}
 G'(x)=D(R\Vert M_x)-D(S\Vert M_x),\qquad
 -G''(x)=\int \frac{(r-s)^2}{xr+(1-x)s}.
\end{equation}
The curvature integrand is bounded there by a constant times $r+s$. The same bound for the first derivative integrands follows from boundedness of $z\log z$ on compact intervals. A nonconstant channel thus has a unique interior maximizer. At $x=\lambda_G$ both divergences equal $C_G$, and
\[
 x^2(-G''(x))=\chi^2(S\Vert M_x)
 \ge \exp(D(S\Vert M_x))-1=\exp(C_G)-1 .
\]
Here $\chi^2(S\Vert M)=\int(dS/dM-1)^2\dd M$, and the inequality is Jensen's inequality under $S$ for $\log(dS/dM)$. The analogous inequality holds with $1-x$ and $R$.

Write $B=G_1-G_0$ and interpolate $G_z=G_0+zB$ by revealing an independent channel choice of probability $z$ along with the output. Since $B$ is concave with zero endpoint values, $B\ge0$ and $B'(x)\le B(x)/x$. With $\lambda=\lambda_{G_z}$ and $C=C_{G_z}$, implicit differentiation gives
\[
 \frac{\dd C}{\dd z}=B(\lambda),\qquad
 \frac{\dd\lambda}{\dd z}=\frac{B'(\lambda)}{-G_z''(\lambda)},\qquad
 \frac{\dd\log\lambda}{\dd z}
 \le \frac{B(\lambda)}{\exp(C)-1}
 =\frac{\dd}{\dd z}\log(1-\exp(-C)).
\]
Integrate and exchange the input labels. The second comparison follows since $(1-\exp(-C))/C$ decreases and $C_1\ge C_0$.

Finally the curvature in \eqref{eq:curvature} is the divergence with convex generator $(t-1)^2/(xt+1-x)$. The second-derivative representation in Lemma~\ref{lem:clip} expresses it as an integral of the two directional $H_t$'s with nonnegative weights. Their domination implies $-G_1''\ge-G_0''$, as required.

For sharpness, sufficiency follows from \eqref{eq:priority}. For necessity first compare binary erasure channels that reveal the input with probabilities $a<b$ and otherwise erase it. The stronger channel can append an independent coin to distinguish the fraction $a/b$ of revelations to retain. Merging outputs yields the weaker channel. Their capacities are $a\log 2$ and $b\log 2$, and both optimal priors are uniform. The proposed comparison forces $f$ to be nondecreasing. Thus $\log f$ is differentiable almost everywhere in the interior.

Now consider the Z-channel
\[
 G_\beta(x)=h((1-\beta)x)-xh(\beta),\qquad
 R=(\beta,1-\beta),\quad S=(1,0).
\]
Its capacity ranges continuously from $\log2$ to zero as $\beta$ goes from zero to one. Fix an interior capacity $C$ at which $\log f$ is differentiable and a corresponding $\beta$. At $\lambda=\lambda_{G_\beta}$ the Jensen bound used above is an equality for $S$, a point mass. Hence $\lambda^2(-G_\beta''(\lambda))=\exp(C)-1$.

For $0<\delta<1$, compare the two channels
\[
 (1-z)G_\beta+zG_\delta,\qquad (1-z)G_\beta+zh ,
\]
again revealing the branch. On the second branch the stronger channel reveals the input. It can append an independent coin of bias $\delta$ so that merging output symbols gives the weaker channel. The difference is $zB_\delta$ with $B_\delta=h-G_\delta$. Differentiate the asserted comparison of $\log\lambda_G-\log f(C_G)$ from the right at $z=0$, where the two sides agree. By the same implicit differentiation,
\[
 \frac{f'(C)}{f(C)}
 \ge \frac{B_\delta'(\lambda)}
 {\lambda(-G_\beta''(\lambda))B_\delta(\lambda)} .
\]
Near $\lambda$ we have $B_\delta(x)=x\delta\log(1/\delta)+O(\delta)$, with the remainder and its first derivative both $O(\delta)$ by the entropy formula. Letting $\delta\downarrow0$ gives $f'(C)/f(C)\ge1/(\exp(C)-1)$ almost everywhere. For $0<a<b\le\log 2$ monotonicity gives
\[
 \log f(b)-\log f(a)\ge\int_a^b(\log f)'(C)\dd C
 \ge\log\frac{1-\exp(-b)}{1-\exp(-a)} .
\]
The first inequality follows by Fatou's lemma for positive forward difference quotients integrated up to $b$ minus the step size. This proves necessity without a continuity assumption.
\end{proof}

For later use the classical binary prior bound \cite[Theorem 1]{KM} is
\begin{equation}\label{eq:prior}
 \exp(-1)\le\lambda_G\le 1-\exp(-1).
\end{equation}
Here is a proof allowing arbitrary output laws. At $x=\exp(-1)$, subtract $r-s$ from the integrand of $G'(x)$. On $s>0$ the result divided by $s$ is
\[
 b(t)=t\log t-(t-1)\log(xt+1-x)-t+1,\qquad t=r/s .
\]
We have $b(1)=b'(1)=0$ and $b''(t)=((1-x)^2-x^2 t)/(t(xt+1-x)^2)$. Thus $b'$ increases through zero and then decreases to zero, so $b\ge0$. On $s=0$ the adjusted integrand is zero. This proves the lower bound, and the upper bound follows by symmetry.

\section{Optimal adaptive sampling under revisions}

At each step the test chooses the next unused observation of either stream. A report at the resulting sizes can rewrite both prefixes within the appropriate budgets, with no consistency required between successive reports. We count observations up to rejection and set the count to infinity if the test never rejects. The four fractions are fixed. A level-$\alpha$ procedure has probability of ever rejecting at most $\alpha$ under each null and every allowed reporting strategy. A reporting strategy can be randomized. For the lower bounds even causal strategies that never revise an earlier report suffice. For the upper bounds we take the supremum over report paths, including choices made with knowledge of the clean future.

Put $e=u_0+u_1$, $f=v_0+v_1$ and let $G_*$ be the channel of a common minimizing pair of Lemma~\ref{lem:clip} for $P,Q,e,f$. Then
\begin{equation}\label{eq:capacity}
 G_*(x)=x\JJ_{(1-x)/x}^{e,f}(P,Q),\qquad
 C=\max_xG_*(x),\qquad \lambda_*=\lambda_{G_*}.
\end{equation}
In particular $C>0$ precisely for $\TV(P,Q)>e+f$.

\subsection{The rule}
Start with one observation from each side. At every subsequent decision, form $p,q$ by the packing rule of Theorem~\ref{thm:fast}. Clip $p,q$ using only $u_0,v_0$, obtaining $\widehat R,\widehat S$. Set $x=n/(n+m)$ and $\widehat M=x\widehat R+(1-x)\widehat S$. After checking for rejection, take the next observation from the first side when
\begin{equation}\label{eq:next}
 D(\widehat R\Vert\widehat M)>D(\widehat S\Vert\widehat M)
\end{equation}
and from the second when the reverse holds. Break ties in favor of the smaller sample and then the first. Stop on $\widehat E_{n,m}(w;u_0,v_0)\ge1/\alpha$. The rule does not use the alternative budgets or either law.

\begin{theorem}[Optimal time to rejection]\label{thm:active}
The rule has level $\alpha$ under exchangeability. Let $b=\log(1/\alpha)$, and let $T_b$ count the observations at rejection. If $C>0$, for every $\epsilon>0$ there are $A,c>0$ such that for $t\ge (1+\epsilon)b/C$,
\begin{equation}\label{eq:upper-time}
 \Prb_{P,Q}\{\sup_{\rm reports}T_b>t\}\le A\exp(-ct).
\end{equation}
For any level-$\alpha$ procedure, even one knowing $P,Q$ and observing full reported values, some causal reporting strategy under $P,Q$ satisfies, for $0<\epsilon<1$,
\begin{equation}\label{eq:lower-time}
 \Prb_{P,Q}\{T_b\le (1-\epsilon)b/C\}\le A\exp(-cb).
\end{equation}
Thus for every $p>0$, over all level-$\alpha$ procedures $\mathcal T$ and alternative reporting strategies $\mathcal A$,
\[
 \inf_{\mathcal T}\sup_{\mathcal A}\E_{\mathcal A}T_b^p
 \ \sim\ (b/C)^p \qquad(\alpha\downarrow0),
\]
and the displayed rank rule attains the equivalent, even with the supremum inside expectation. If $C=0$, \eqref{eq:lower-time} holds with any fixed multiple of $b$ in place of $(1-\epsilon)b/C$.
\end{theorem}

\begin{proof}[Proof of the upper bound]
Validity follows from \eqref{eq:global} for \eqref{eq:fast}. Run the sampling rule indefinitely, ignoring the stopping instruction. Let $L_t$ be the maximum of zero and all log evidence seen through $t$ observations. We prove that for every $0<\eta<C$,
\begin{equation}\label{eq:peak}
 \Prb_{P,Q}\{\inf_{\rm reports} L_t<(C-\eta)t\}\le A_\eta\exp(-c_\eta t).
\end{equation}
Let $\widehat G$ denote the current channel of $\widehat R,\widehat S$. By \eqref{eq:curvature} each first-side draw after initialization occurs at $x\le\lambda_{\widehat G}$, and each second-side draw at $x\ge\lambda_{\widehat G}$. This includes a constant channel by the tie rule. Consequently \eqref{eq:prior} gives $\min(n,m)\ge (n+m)\exp(-1)-1$ by induction. At every sufficiently large total size $s=n+m$ we are in the first branch of \eqref{eq:fast}, and
\[
 s\widehat G(x)=\log\widehat E_{n,m}+O(\log^2(s+1)).
\]

Fix a partition $\pi_j$ and $\delta>0$. Let $G_0$ be the channel from clipping $P_j,Q_j$ at $e+\delta,f+\delta$, with capacity $C_0$. We can arrange $C_0>C-\eta/2$ by \eqref{eq:limit} at $\lambda_*$, first choosing $j$ large and then $\delta$ small using a fixed mesh lower bound. Fix $0<\zeta<1$. Except on an event of probability $A\exp(-ct)$, for all sufficiently large $t$ the following comparison holds at every size $\zeta t\le s\le t$ and on every possible path:
\begin{equation}\label{eq:dom}
 H_a(\widehat R,\widehat S)\ge H_a(R_0,S_0),\qquad
 H_a(\widehat S,\widehat R)\ge H_a(S_0,R_0)\qquad(0<a\le1).
\end{equation}
Indeed apply coordinatewise Hoeffding bounds on the fixed partition to both clean prefixes of all lengths between $\zeta t\exp(-1)-1$ and $t$, keeping their total variation errors below $\delta/2$. For large $t$ we have $r_n<\delta/2$ in \eqref{eq:round}. The positive parts of the two adjusted $H_a$'s are precisely the $H_a$'s of the clipped pair by Lemma~\ref{lem:clip}.

Consider the last first-side draw through time $t$. If its preceding size $s$ is at least $\zeta t$, then concavity from zero and Theorem~\ref{thm:channel} give, with $n$ the preceding first count,
\[
 n=sx
 \le s\widehat G(x)\frac{\lambda_{\widehat G}}{C_{\widehat G}}
 \le \big(L_t+O(\log^2(t+1))\big)\frac{\lambda_{G_0}}{C_0}.
\]
Otherwise this draw leaves at most $\zeta t+1$ first observations. Apply the symmetric argument at the last second-side draw, possibly with a completely different report. Adding both bounds gives
\[
 t\le 2\zeta t+2+\frac{L_t+O(\log^2(t+1))}{C_0}.
\]
Choose $\zeta$ small enough that $(1-2\zeta)C_0>C-\eta$. This proves \eqref{eq:peak} and hence \eqref{eq:upper-time} by taking $\eta$ small relative to $\epsilon$, absorbing integer rounding in the constants.
\end{proof}

\subsection{A causal comparison for any sampling policy}

We give the converse for a finite list of comparisons at once. In source $i$, a draw from either side costs $c_i>0$. Under the alternative use independent pairs of clean streams with laws $P_i,Q_i$, and allow each source its own four fractions. Write $C_i$ for the capacity in \eqref{eq:capacity} and
\[
                         C_{\max}=\max_i C_i/c_i .
\]
The null includes independent sources with any common iid law within each source. A policy can choose any source and side after seeing all its past reports and can use private randomness. Let $T_b$ now denote the cost up to rejection.

For a cost allocation $z=(z_{iX},z_{iY})_i$ in the probability simplex $\mathcal D$ on the source-side pairs, let $s_i=z_{iX}+z_{iY}$. Define the continuous information per unit cost
\begin{equation}\label{eq:allocation}
 \Psi(z)=\sum_{i:s_i>0}\frac{s_i}{c_i}G_{*,i}(z_{iX}/s_i),\qquad
 \max_{z\in\mathcal D}\Psi(z)=C_{\max}.
\end{equation}
At rejection $Z_b$ denotes the fractions of total cost spent on the respective pairs. For rejection before any draws, choose an arbitrary fixed allocation.

\begin{lemma}[A strong converse with prefix budgets]\label{lem:causal}
Let $F$ be a nonempty closed subset of $\mathcal D$. For $h>0$ with $h\max_F\Psi<1$, under every level-$\exp(-b)$ policy there is a causal alternative reporting strategy such that
\[
                   \Prb\{T_b\le hb,\ Z_b\in F\}\le A\exp(-cb).
\]
The constants are independent of the policy. The strategy can report each record once and keep that report fixed. For $F=\mathcal D$ and $C_{\max}>0$ this rules out costs below $b/C_{\max}$ by any fixed positive fraction.
\end{lemma}

\begin{proof}
Write $D_F=\max_F\Psi$ and fix small $\xi>0$. We construct one auxiliary pair $R_i,S_i$ per source and a finite list of tuples of null laws $(H_i)_i$. The distances from $P_i,Q_i$ to $R_i,S_i$ are strictly below the combined radii when positive, and zero for a zero radius. For every $z\in F$ some tuple satisfies
\begin{equation}\label{eq:least-null}
 \sum_i \frac{z_{iX}D(R_i\Vert H_i)+z_{iY}D(S_i\Vert H_i)}{c_i}
 <D_F+\xi .
\end{equation}
All four laws in source $i$ have bounded densities against $H_i$.

Indeed, mix each clipped pair with a small proportion $\nu>0$ of $P_i,Q_i$ to give slack. By joint convexity its information at every input probability increases by at most $\nu\log2$. For fixed $z$, let $H_i$ be the mixture of $R_i,S_i$ with weights proportional to $z_{iX},z_{iY}$, arbitrary if $s_i=0$, followed by mixing in a proportion $\theta>0$ of $(P_i+Q_i+R_i+S_i)/4$. Each divergence bearing a positive weight increases by at most $-\log(1-\theta)$ in the last step. This gives \eqref{eq:least-null} for sufficiently small $\nu,\theta$ since the total weight is at most $1/\min_i c_i$. The same tuple works in a neighborhood by continuity of the linear form. Compactness gives a finite list.

In each source, omitting the source subscript, couple each side of the true alternative stream to an auxiliary stream. For its first $r=\lceil\tau b\rceil$ draws the two streams coincide with the true alternative law, where $\tau>0$ will be small. Thereafter couple $P$ to $R$ or $Q$ to $S$ maximally and independently per record. All these experiments are independent across sides and sources. On a first-side mismatch assign the edit to the alternative with probability $u_1/e$, otherwise to the auxiliary side. Use $v_1/f$ on the second side, omitting the rule at zero denominators. The assigned side copies the other value, producing a common report. If its prefix allowance would be exceeded, suppress the edit. For each positive allowance fraction $w$, assignments after $r$ have probability strictly below $w$ by the slack. At any length $k>r$ their chance of exceeding $\lfloor kw\rfloor$ is bounded by $\exp(-c k)$ by Hoeffding's inequality. Zero allowances receive no assignments. Summing over lengths and the finite list of streams, the two reported experiments coincide for all draws except with probability $A\exp(-c r)$, using the same policy randomness.

These are realizable reporting strategies. Condition the recordwise couplings on the true record for the alternative strategy and on the auxiliary record for the auxiliary strategy. Regular conditional laws exist on standard Borel spaces. Each strategy uses local randomization, counters and the current record. Applying the auxiliary strategy unchanged to iid $H_i$ records in each source is admissible under the null, since the suppression rule enforces every prefix allowance on every path.

Compare the auxiliary experiment with each listed null through cost $hb$, including the underlying chosen records and the randomizations. Given the past, the policy and reporting kernels are identical in this comparison. Thus the likelihood ratio is the product of the recordwise density ratios. Stop before exceeding the cost or on rejection. Write $c_0=\min_i c_i$. In at most $hb/c_0$ draws the first $r$ records on each side contribute at most $Br$ in total log likelihood for a finite $B$, by bounded densities. For each later draw with auxiliary law $U$ the conditional log moment generating function of its log likelihood is at most $s(D(U\Vert H_i)+\xi)$ at a common small $s>0$. This follows by right differentiation at zero for finitely many laws with upper bounded log densities.

Subtract the indicated conditional divergence plus $\xi$ on each later draw. Iterating the conditional exponential bound, padding stopped paths by zeros, shows that the resulting sum exceeds $\xi b$ with probability at most $\exp(-s\xi b)$ for each listed null. Outside this exceptional event, on rejection by cost $hb$ with $Z_b$ satisfying \eqref{eq:least-null} for that tuple, total log likelihood is at most
\[
 Br+hb\big(D_F+\xi+\xi/c_0\big)+\xi b .
\]
Choose $\xi$ small and then $\tau$ small so this is at most $(1-\kappa)b$ for some $\kappa>0$ and large $b$. The null rejection probability is at most $\exp(-b)$. Hence the auxiliary probability of the indicated rejection event is at most $\exp(-\kappa b)+\exp(-s\xi b)$. Sum over the finite cover and add the coupling failure probability.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:active}]
Apply Lemma~\ref{lem:causal} with one unit-cost source. Bound the moment from below on the event of no rejection by $(1-\epsilon)b/C$ and from above by integrating \eqref{eq:upper-time} past $(1+\epsilon)b/C$. Then let $\epsilon\downarrow0$.
\end{proof}

\section{Choosing among heterogeneous comparisons}

Under the joint null assume invariance of the clean arrays of any fixed finite prefix sizes under separate pooled permutations within each source. This holds for independent exchangeable sources. Use the single-source rule to choose sides, starting with $X$ then $Y$ on the first two visits to each source. Only the joint threshold below stops sampling. Record
\[
 L_i(k)=\max\big(\{0\}\cup\{\log\widehat E\text{ recorded in source }i
                   \text{ through its }k\text{th draw}\}\big).
\]
A source receives a report on each of its draws. Set $L_i(0)=L_i(1)=0$. Retain its previous maximum even when the next report revises all allowed coordinates. With $d$ sources and current draw counts $k_i$, reject when
\begin{equation}\label{eq:product}
                  \sum_{i=1}^d L_i(k_i)\ge b+d\log 2 .
\end{equation}
At draw numbers $j^2$, $j=1,2,\ldots$, cycle through the $d$ sources in order. At every other draw choose a source maximizing $L_i(k_i)/(c_i k_i)$, giving unsampled sources priority and resolving ties by index.

\begin{theorem}[Optimal sampling across and within sources]\label{thm:sources}
This policy has level $\exp(-b)$. For $C_{\max}>0$, every $p>0$ and independent alternative sources, its worst $p$th cost moment is asymptotic to $(b/C_{\max})^p$, the optimum over full-data adaptive policies. For every $\epsilon>0$ and $t\ge(1+\epsilon)b/C_{\max}$,
\[
                 \Prb\{\sup_{\rm reports}T_b>t\}\le A\exp(-c\sqrt t).
\]
The upper bounds only require the stated marginal alternative law within each source. If $C_{\max}=0$, the converse in Lemma~\ref{lem:causal} holds for every $h>0$.
\end{theorem}

\begin{proof}
Each $\exp(L_i)$ is bounded by one plus the clean envelope from Theorem~\ref{thm:fast}. Products of these bounds have expectation at most $2^d$. Indeed, on finite truncations of the envelopes average over independent pooled permutations within the largest prefixes of the respective sources. Conditional on the arrays this averaging factors, and each individual permutation average of the truncated envelope is at most one by the exchangeable-null proof. Pass to the limit by monotone convergence. Markov's inequality proves validity of \eqref{eq:product}.

For the cost bound continue past rejection and fix a best source $i_*$. At cost at least $\zeta t$ with $0<\zeta<1$, it has received at least $a_\zeta\sqrt t$ draws for all large $t$, since each draw costs at most $\max_i c_i$ and the square times cycle. By \eqref{eq:peak} and summing a geometric series, except with probability $A\exp(-c\sqrt t)$ its index stays above $C_{\max}-\eta$ at all such costs, uniformly over reports, for any fixed $0<\eta<C_{\max}$. Here the envelope over paths permits arbitrary dependence of the source choices on the other sources.

Consider the longest prefix of draws of cost at most $t$. In each source take its last nonsquare draw in this prefix whose preceding cost was at least $\zeta t$, if there was one. Just before that draw its index was at least $C_{\max}-\eta$, so its retained maximum pays at least this rate times the entire preceding cost spent on that source. The uncovered cost is at most $\zeta t+O(\sqrt t+1)$, accounting for early draws, square times, one final selected draw per source and the unused fraction of the budget. Thus
\[
 \sum_i L_i(k_i)\ge(C_{\max}-\eta)\big((1-\zeta)t-O(\sqrt t+1)\big).
\]
Choose $\eta,\zeta$ small relative to $\epsilon$ to obtain \eqref{eq:product} for large $t$. Integrate the tail as before and apply Lemma~\ref{lem:causal}.
\end{proof}

\begin{corollary}[Necessary allocation and pathwise optimality]\label{cor:allocation}
Assume $C_{\max}>0$. For any family of level-$\exp(-b)$ policies attaining the optimum in Theorem~\ref{thm:sources} for some $p>0$, there exist causal alternative reporting strategies under which
\[
         T_b/b\longrightarrow 1/C_{\max},\qquad
         \operatorname{dist}(Z_b,\operatorname*{arg\,max}\Psi)\longrightarrow0
         \qquad\text{in probability}.
\]
Only sources maximizing $C_i/c_i$ can have positive weight in an optimal allocation, and each used source has first-side proportion $\lambda_{G_{*,i}}$.

For the single-source rank rule with $C>0$, almost surely
\[
 \lim_{t\to\infty}\frac{\inf_{\rm reports}L_t}{t}=C,\qquad
 \lim_{b\to\infty}\frac{\sup_{\rm reports}T_b}{b}=\frac1C .
\]
Along every sequence of report paths with $T_b/b\to1/C$, the proportion of first-side draws at rejection tends to $\lambda_*$. In particular the clean rule learns the optimal allocation almost surely.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:causal} with $F=\mathcal D$ and $h$ just below $1/C_{\max}$. Also apply it outside an arbitrary open neighborhood of $\operatorname*{arg\,max}\Psi$, with $h$ just above $1/C_{\max}$, since the maximum there is strictly smaller. To use the same auxiliary pairs and reporting strategy in both applications, choose the mixing proportions and initial fraction small enough for both finite covers. Taking a diagonal sequence as the neighborhoods and margins shrink makes the lower tail of $T_b/b$ below $1/C_{\max}$ by any fixed margin vanish. The optimal moment bound then forces convergence in probability. More explicitly, to control the allocation outside a fixed neighborhood, also retain its fixed upper time margin in the diagonal sequence. This is possible by including the first $k$ covers at stage $k$ and choosing $b$ sufficiently large for all of them. The characterization of the maximizers follows from \eqref{eq:allocation} and strict concavity on every positive-capacity source.

For the second assertion, \eqref{eq:peak} gives the lower growth bound. With $b=(C+\eta)t$ the event that every path reaches $b$ by $t$ has probability at most $A\exp(-ct)$ by Lemma~\ref{lem:causal}, since it entails rejection even under its causal strategy. Apply Borel--Cantelli and invert the nondecreasing worst running maximum. For the allocation use the last-draw bounds in the proof of Theorem~\ref{thm:active} at the time of rejection. Every log evidence used in a sampling decision before rejection is below $b$. Thus for $T_b/b\to1/C$ the limiting upper bounds on the two counts divided by $b$ are $\lambda_*/C$ and $(1-\lambda_*)/C$. Indeed one may take a countable sequence of $\zeta\downarrow0$ and comparison channels with $C_0\uparrow C$, applying Borel--Cantelli to \eqref{eq:dom}. Their two normalized probabilities converge to the stated ones by Theorem~\ref{thm:channel}, since $G_*$ dominates every comparison channel in both directional $H_a$'s and the sums converge to $1/C$. The two bounds add to the limiting total, so both are attained.
\end{proof}

For an illustration take clean $P=\operatorname{Bernoulli}(q)$ and $Q=\delta_0$ with $q$ small. Then $G_*(x)=h(xq)-xh(q)=-xq\log x+O(q^2)$ uniformly in $x$. Thus $\lambda_*\to1/\mathrm e$ and $C\sim q/\mathrm e$. With $d$ unit-cost comparisons, only one of this form and the rest null, the information rate of equal sampling over all sources and sides is asymptotic to $q\log(2)/(2d)$. The adaptive rule gains a factor approaching $2d/(\mathrm e\log2)$ as $q\downarrow0$, taking the small-level limit first.

\end{document}